\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amsthm,amssymb,mathtools,booktabs}
\usepackage[margin=1.02in]{geometry}
\usepackage{graphicx,caption,fancyhdr}
\usepackage[hidelinks]{hyperref}
\makeatletter
\renewcommand\@maketitle{%
  \newpage\thispagestyle{plain}
  \noindent{\LARGE\bfseries\raggedright\@title\par}
  \vspace{8pt}\noindent{\large\@author\par}%
  \vspace{2pt}\noindent{\small EQP.ai research laboratory\par}
  \vspace{8pt}\hrule height 0.4pt\relax\vspace{4pt}}
\makeatother
\hypersetup{pdftitle={Which Hall integers fit a calibrated orbital intensity?},pdfauthor={Mark Gladden - Astra 6.2}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\T}{\mathbb T}
\newcommand{\CC}{\mathbb C}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\RR}{\mathbb R}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\oo}{\mathcal O}

\newcommand{\wt}{\operatorname{wind}}
\newcommand{\arsh}{\operatorname{arsinh}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\divi}{\operatorname{div}}

\title{Which Hall integers fit a calibrated orbital intensity?}
\author{Mark Gladden - Astra 6.2}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Can a single orbital probability distinguish Hall integers? For a rank-one analytic band on a closed oriented surface, we compute the degrees compatible with the measured probability from conjugate pairs in its local factorizations, even when the zero set contains curves. With two orbitals the complementary probability must admit the same degree; with three or more there is no further constraint. Every finite signed-sum set occurs on the torus, with two-orbital finite-range witnesses at fixed energies for all its members. For any realizable finite-range two-orbital probability, the reduced numerator of a rational function of that probability determines the exact Hall set without energy data. With both diagonal spectra fixed and the off-diagonal zeros transverse, continuation to a prescribed complex neighborhood ties the choices at nodes on the same divisor component; the total signed index must vanish. These conditions yield exact direction-dependent thresholds and families with independently prescribed thresholds. At bounded norm and positive gap, opposite parities can nevertheless give exponentially close weights and energies as the hopping range grows.
\end{abstract}

\section{The inverse question}

Suppose a probe reports the occupation of one calibrated orbital at every
momentum. Can one infer, for example, whether the occupied band has Hall
integer of magnitude three? Consider the two-orbital symbol with transverse
components $\sin(3x),\sin y$ and longitudinal component
$-1+\cos(3x)+\cos y$. Keep the second-orbital population of its lower band.
Among two-orbital Hamiltonians of finite hopping range, only $-3$ and $3$ fit.
Among two-orbital analytic Hamiltonians, $-1$ and $1$ also fit, even at
the original energies. If only the same population is measured and a third
orbital is allowed, every odd integer from $-9$ to $9$ fits. In particular,
knowing an orbital population is not the same as knowing how many unobserved
channels share its complement. Figure~\ref{fig:one} displays the three sets.

\begin{figure}[htb]
\centering\includegraphics[width=\linewidth]{figures/one-intensity.pdf}
\caption{\textbf{One calibrated population, three sets of completions.}
Dots mark attainable integers for the $d=3$ instance of
\eqref{eq:threesets}; dashes are excluded. No even integer is allowed.
The middle row is attainable at fixed band energies. The bottom row fixes
only the measured population, not a two-band spectral multiplicity.}
\label{fig:one}
\end{figure}

We use a fixed periodic Hilbert space and labeled momenta. An analytic
rank-one orthogonal projector $P$ defines a Hermitian line $L=\operatorname{im}P$
on a compact connected oriented real-analytic surface $X$ without boundary.
For a fixed unit vector $e$, the observable is
\[
 F(x)=\langle e,P(x)e\rangle=\|P(x)e\|^2 .
\]
If $e$ spans $L_{x_*}$, this is the registered reference intensity
$\tr(P(x)P(x_*))$ and $F(x_*)=1$. Conversely, calibration and this last
equality force that reference ray. Neither a relative phase nor the
two-point kernel at arbitrary pairs is measured. We call
$C=\langle c_1(L),[X]\rangle$ the Hall integer and use
$C=\frac{\ii}{2\pi}\int\tr P[\partial_xP,\partial_yP]\,\dd x\,\dd y$
on the oriented flat torus. A convention reversing all signs gives the same
sets of alternatives.

The inverse problem has three distinct factorizations. For analytic bands
without a prescribed continuation domain, local branches of a section norm
determine which line bundles can carry it (Sections~\ref{sec:germs}--\ref{sec:design}).
In the finite-range two-orbital class, global Laurent factors take the place
of local branches. A cancellation argument makes their winding contributions
accessible without energy data (Section~\ref{sec:finite}). Between these
cases, prescribing two directional decay exponents amounts to fixing a
complex domain on which branches must continue together. For complete
diagonal spectral measures we determine which signs can be assigned on
that domain and compute two explicit families (Sections~\ref{sec:strip}--\ref{sec:multi}).
Section~\ref{sec:noise} describes the cost of exactness.

These distinctions do not replace the usual signed-index formula for a
two-band Chern number \cite{sticlet} or its reduction to a band-inversion
surface \cite{zhang}. Pachos et al.\ already inferred Chern parity from
density information under particle-hole symmetry \cite{pachos}. Protected
overlap nodes \cite{hb} and the signed node degrees of a spectral channel
\cite{hf} explain why a zero contains topological information. Misawa and
Yamaji relate diagonal Green-function zeros to band inversion
\cite{misawa}. Here the sign at a zero is not available; the question is
which simultaneous choices come from a single global Hamiltonian.
Conjugate-factor allocation in Fourier phase retrieval is classical
\cite{hayes,lawton}. Real-analytic sums of squares and their relation to
bundles have a long history \cite{br,jaw}. In particular, representing
a norm by two global scalar squares is exactly the degree-zero special
case of the norm problem below. For the bundle formulation in global
sum-of-squares problems see also Acquistapace, Broglia and Fernando
\cite{abf}. We make no priority claim for general
norm gluing, for a node count, or for conjugate-factor flips.

\section{Line degrees carried by a prescribed norm}\label{sec:germs}

Let $\Sigma(A)$ be the set of Chern integers of real-analytic Hermitian
lines admitting an analytic section with squared norm $A$. Real analyticity
here means analyticity in two \emph{real} variables, not holomorphic
dependence on a complex coordinate of $X$. At a real point use oriented
coordinates $(x,y)$ and complexify the convergent Taylor series. In
$\CC\{x,y\}$ let $h^*$ denote coefficient conjugation. Factorizations
are up to multiplication by a unit. A pair $\{h,h^*\}$ of nonassociated
irreducibles through the point has an isolated common complex zero, so
the real zero of $h$ is isolated. Write $w(h)=\wt_{\partial D}h$
on a small positively oriented real disk. Other factors may vanish on
the circle. This winding uses only the factor $h$.

\begin{theorem}[Norm spectrum]\label{th:germs}
Let $0\not\equiv A\ge0$ be real analytic on $X$. List the nonself conjugate
prime pairs of its germs at real points, one representative $h_j$ per
pair at each point. Let $m_j$ be its multiplicity in $A$ and $w_j=w(h_j)$.
The list is finite, its two members have equal multiplicity, and
\begin{equation}\label{eq:norm}
 \Sigma(A)=
 \left\{\sum_j(2b_j-m_j)w_j:\ b_j\in\{0,\dots,m_j\}\right\}.
\end{equation}
In particular $\Sigma(A)$ has just one parity. It is $\{0\}$ if the
list is empty, even when $A$ has real zero curves.
\end{theorem}

\begin{proof}
The regular local ring $\CC\{x,y\}$ is factorial. Because $A^*=A$,
conjugation permutes its prime factors with multiplicity. If $g^*=vg$
with $v$ a unit, at least one of $g+g^*$ and $\ii(g-g^*)$ is $g$ times
a unit, since $1+v$ and $1-v$ cannot both vanish at the center. We
therefore choose real generators for self-associated primes. Their
multiplicities are even. To see this without assuming a local norm
representation, normalize the irreducible complex plane-curve germ
of a real generator. Its normalization is a disk, and conjugation
lifts to an antiholomorphic involution fixing the unique point over
the center. A local holomorphic parameter $z$ can be chosen real under
this involution: one of $z+z^*$ and $\ii(z-z^*)$ has nonzero derivative.
Its real axis maps to an arc of smooth real points of the branch away
from the center. Shrinking excludes intersections with other branches
and singularities of the reduced curve there. A reduced real defining
function changes sign transversely at such a point, so an odd exponent
would contradict $A\ge0$.

Distinct plane branches intersect only at the center of a sufficiently
small representative disk. A nonself branch can thus have no real points
off the center there. Each remaining branch, away from the center and
at a real point, is smooth and self-associated. This proves local
finiteness of the points with nonself pairs, including near a crossing
of real branches. Compactness gives finiteness. Dividing out the
factors now gives on a disk about each center
\begin{equation}\label{eq:factor}
 A=u\,a^2\prod_j(h_jh_j^*)^{m_j},\qquad
 f_b=\sqrt u\,a\prod_j h_j^{b_j}(h_j^*)^{m_j-b_j}.
\end{equation}
Here $a$ is the product of real generators with their half exponents.
The remaining real unit $u$ is positive on the dense nonzero set and
hence positive throughout the disk. Thus $f_bf_b^*=A$. Conversely
every coefficient of a local section in a unit frame has this form
up to an analytic unit of modulus one, by unique factorization.

Remove small disjoint closed inner disks about the exceptional points,
allowing collar overlaps for gluing. Off the centers there exist local
signed real square roots of $A$. They differ on connected overlaps by a
constant sign, by the analytic identity theorem even across common zeros.
They define a real metric line with a section there. On each annulus
the particular root $\sqrt u\,a\prod_j |h_j|^{m_j}$ gives a frame convention
for this line: it need not itself be nowhere zero, but its ratio to any
local signed root extends as a constant sign. Extend the real line inside
the disks using this convention as the boundary frame. Its complexification
has degree zero, being isomorphic to its conjugate and $H^2(X;\ZZ)$
having no $2$-torsion.

Replace each filling by a complex line in which the local section
coefficient is $f_b$. Its ratio to the annular root, after canceling
the real zeros, is the unit phase $\prod_j(h_j/|h_j|)^{2b_j-m_j}$.
It is analytic on the annulus. These transitions glue a line and section
of the required norm. Their winding numbers add to its degree by disk
clutching. Equivalently, they are the local indices of extensions of the
outer frame in the chosen oriented disks. Choosing the opposite frame
convention negates the whole set in \eqref{eq:norm}, which is symmetric.
Every choice is independent. Conversely, off the centers, dividing an
arbitrary section coefficient by each signed root identifies its line
with the complexified root line. The ratio extends across zeros since
the self-associated local divisors occur at the same half multiplicities.
Inside a disk its coefficient is $f_b$ times a unit whose winding is
zero. Thus every obstruction was already counted. Changing representatives
by units, coordinates by oriented coordinates, or a branch by its
conjugate leaves the stated set unchanged.
\end{proof}

Nondegenerate zero minima give one pair of unit weight by the analytic
Morse lemma. The leading vanishing order need not suffice at a degenerate
zero. For $z=x+\ii y$, the two norms $|z^m|^2$ and
$|z^m+\epsilon\bar z^{m+1}|^2$ agree through order $2m$.
The first has multiplicity $m$ and unit winding. The second has a
single pair of weight $m$ for $\epsilon\ne0$; irreducibility is checked
in Section~\ref{sec:design}. A channel that vanishes identically carries
no restriction by itself. In that case $\Sigma(0)=\ZZ$, since the zero
section works on any line and every topological degree admits an analytic
representative (for example by analytic approximation of a classifying
map to the sphere).

\section{What an unmeasured orbital can change}\label{sec:orbitals}

\begin{lemma}\label{lem:analytic}
Two analytic Hermitian lines of equal degree on $X$ are analytically
unitarily isomorphic. Any such line $E$ has two analytic sections
$\eta_1,\eta_2$ with $\|\eta_1\|^2+\|\eta_2\|^2=1$.
\end{lemma}
\begin{proof}
By Grauert's embedding theorem \cite{grauert} the real-analytic total
space embeds real analytically in some Euclidean space. Differentiate
its coordinate functions along fibers at the zero section. The resulting
real linear forms separate fiber directions. The complex-linear forms
$\ell(v)-\ii\ell(\ii v)$ therefore give finitely many analytic generators
of $E^*$, and Hermitian duality gives generators of $E$.
Let there be $r$ generators. At any base point the pairs of constant
coefficient vectors in $\CC^{2r}$ whose two combinations both vanish
are a complex codimension-two subspace. The incidence set over $X$ is
a vector bundle of real dimension $4r-2$, smaller than $4r$.
Its projection to the coefficient space has measure zero by Sard's
theorem. A pair outside this image, divided by the positive square
root of its sum of squared norms, has the desired normalization.

For the first assertion the Hom line has degree zero, hence is topologically
trivial by classification of complex lines. Expand a continuous unit
section $t$ in analytic generators $s_j$: the coefficients are the
metric frame coefficients $\langle s_j,t\rangle/\sum_k\|s_k\|^2$
with inner product linear in its second slot. Approximate these
continuous functions uniformly by real-analytic complex functions,
using Stone--Weierstrass on a real-analytic embedding of $X$. The
resulting analytic section is nonzero for a sufficiently close approximation.
Normalizing produces a unitary analytic isomorphism.
\end{proof}

\begin{theorem}[Orbital count]\label{th:orb}
For a nonconstant real-analytic weight $0\le F\le1$, the sets of
attainable Hall integers in one, two, and at least three calibrated
orbitals are respectively
\begin{equation}\label{eq:orb}
 \varnothing,\qquad \Sigma(F)\cap\Sigma(1-F),\qquad \Sigma(F).
\end{equation}
If $F(x_*)=1$, these are also exactly the sets for the registered
reference slice there. For any finite list of real-analytic $F_j\ge0$ with $\sum_{j=1}^N F_j=1$,
the exact Hall set for the specified whole diagonal $(F_1,\ldots,F_N)$
is $\bigcap_{j=1}^N\Sigma(F_j)$, also for constant entries.
\end{theorem}

\begin{proof}
Projected basis vectors $Pe_j$ are sections of the occupied line with
squared norms $F_j$. Conversely put sections $s_j$ of the prescribed
norms on one metric line $L$, using Lemma~\ref{lem:analytic} whenever
their initial lines have equal degree. Let $T:\CC^N\to L$ have columns
$s_j$. Since $\sum_j\|s_j\|^2=1$, $TT^\dagger=1_L$ and
$T^\dagger T$ is a projector with those diagonal entries. Its image is
isometric to $L$ via $T^\dagger$. This proves the full-diagonal and
two-orbital statements. In one orbital the sole projector is the identity;
its only possible weight is one and its degree is zero.

For any $c\in\Sigma(F)$ choose $(L,s)$ of degree $c$, and choose any
$(K,t)$ with $\|t\|^2=1-F$. Such a line exists by Theorem~\ref{th:germs}.
Choose the two normalized generators of $\operatorname{Hom}(K,L)$
from Lemma~\ref{lem:analytic}. The sections $s,\eta_1t,\eta_2t$
have summed squared norm one, so the construction gives a three-orbital
realization. Append zero columns to increase the dimension. If all
weight is on the calibrated orbital at $x_*$, the projector there must
be that orbital, proving the reference assertion. A positive analytic
half-splitting $R$ can be imposed using $H=R(I-2P)$. When $N>2$, the
upper eigenvalue in this construction has multiplicity $N-1$.
\end{proof}

The constant cases illustrate the difference between a section and a band.
For $F\equiv c$ with $0<c<1$, the projected orbital never vanishes, so only degree
zero occurs, realized by a constant ray in two or more orbitals. For
$F\equiv1$ the projector is the measured ray itself. For $F\equiv0$ it
lies in the fixed orthogonal complement. With two orbitals this again
forces a constant ray; with three or more, every integer occurs. Indeed
Lemma~\ref{lem:analytic} realizes any line in the two-dimensional
unmeasured space by two normalized sections and the construction above.

\paragraph{A case in which no two-orbital band exists.}
On the sphere take $t=(1+n_z)/2$ and $F=t^r$, $r\ge1$ integer.
In the stereographic coordinate centered at the south pole $t$ is a
positive unit times $|z|^2$. The unique zero of $F$ gives $r$ copies
of unit winding. At the north pole $1-t^r=(1-t)(1+\cdots+t^{r-1})$
has a single such pair. Thus three orbitals give the whole list
$-r,-r+2,\dots,r$. Two give $\{-1,1\}$ for odd $r$ and no solution
for even $r$. For $r=2$ the global analytic unit vector
\[
 \left(t,\ \tfrac12\sqrt{1+t}\,(n_x+\ii n_y),\
                   \sqrt{1+t}\,(1-t)\right)
\]
is a degree-zero realization, as $n_x^2+n_y^2=4t(1-t)$.
On a torus the degree-one texture in Section~\ref{sec:three} with $d=1$
has three simple south and one simple north preimages. Pulling back
$t^2$ gives only even possibilities for $F$ and only odd possibilities
for $1-F$, again precluding two orbitals.

\paragraph{Other probes and regularity.}
An isolated analytic rank-$r$ projector and a fixed isometric $r$-frame $V$
give $\det(V^\dagger P V)$ as the squared norm of the projected exterior
reference vector in $\bigwedge^r\operatorname{im}P$. It is a determinant measurement, not a sum of intensities. If not identically dark, it fixes the
parity of the \emph{total} first Chern number, not each band index.
The same argument applies to an analytic, isolated finite-volume
ground-state line on a boundary-twist torus in a globally periodic
trivialization. There is no conclusion about its contrast in the
thermodynamic limit. For smooth bands alone the parity assertion fails.
In a torus disk let $\theta(r)$ go from $\pi$ on a small central disk
to zero near the outer boundary with a smooth flat interpolation.
Use sphere maps $(\sin\theta\cos(j\phi),\sin\theta\sin(j\phi),\cos\theta)$
for $j=0,1$, constant off the disk. They have the same height while
their degrees have magnitudes zero and one (integrate the polar area
form). Flatness ensures smoothness throughout.

\section{Prescribing the alternatives}\label{sec:design}

On $\T^2=(\RR/2\pi\ZZ)^2$ write a trace-free Hermitian symbol as
\begin{equation}\label{eq:ham}
 H(m,w)=\begin{pmatrix}m&\bar w\\w&-m\end{pmatrix},\qquad
 R=(m^2+|w|^2)^{1/2}>0,\qquad
 n=(\Re w,\Im w,m)/R .
\end{equation}
The lower projector is $(I-n\cdot\sigma)/2$, where $\sigma$ are the
Pauli matrices. Their commutator identity gives $C=\deg n$ in our
convention. If the north pole has isolated preimages, this degree is
the sum there of the local windings of $w$ in positively oriented
circles. This follows by using the upper hemisphere coordinate with
first two components $\Re w/R,\Im w/R$ and excising the complement
of small disks in the degree calculation. A simple zero contributes
the sign of the real Jacobian, but simplicity is unnecessary.

\begin{theorem}[Prescribed signed sums]\label{th:signed}
For any multiset of positive integers $w_1,\ldots,w_J$, one registered
reference intensity on $\T^2$ has, against analytic rank-one competitors
of arbitrary finite dimension, exactly the alternatives
\[
 \left\{\sum_{j=1}^J \epsilon_j w_j:\ \epsilon_j=\pm1\right\}.
\]
Every member has a two-orbital finite-range realization at the same
two energy functions and the same diagonal probabilities. Conversely
these finite signed-sum sets are the only shapes possible for a
nonzero single analytic channel with unrestricted orbital count.
\end{theorem}
\begin{proof}
The converse follows by writing the $j$th term in \eqref{eq:norm}
as a sum of $m_j$ signed copies of $|w_j|$, discarding zero weights.
The empty multiset gives a constant band. For a nonempty multiset put
\[
 z=\sin x+\ii\sin y,\qquad M=-1+\cos x+\cos y,\qquad
 q_j=z^{w_j}+\delta_j\bar z^{w_j+1},
\]
with distinct $0<\delta_j<1/\sqrt2$. Take $D_\epsilon$ to be the product
using $q_j$ for $\epsilon_j=+1$ and $\bar q_j$ for $\epsilon_j=-1$.
At $z\ne0$ the first term strictly dominates in each $q_j$.
At the four zeros of $z$ the masses are $1,-1,-1,-3$. Hence
$H(M,D_\epsilon)$ is finite range and gapped. It has the same energies
and diagonal weights for all signs. The occupied line at the negative-mass node $(\pi,\pi)$ is the first
orbital. Use it as reference. The measured first-orbital intensity is
$F=(1-M/R)/2$. It vanishes only at the origin, where
$F=|D_\epsilon|^2/[2R(R+M)]$ locally.

In the complexified germ at the origin $U=z,V=\bar z$ are independent
analytic coordinates. The distinguished polynomial
$U^w+eV^{w+1}$ is irreducible in $\CC\{U,V\}$: its $w$ roots over the
punctured $V$-disk are permuted in one cycle by continuation about zero,
since $w$ and $w+1$ are coprime. A nontrivial Weierstrass factor would
give a proper nonempty invariant subset. Different orders distinguish
different $w$'s. For equal orders, a common factor at distinct $e$ would
divide $V^{w+1}$, which is impossible. Conjugation interchanges
the distinct tangent cones $U^w$ and $V^w$. The winding on the real slice
is $w$ by strict domination on a small circle, since $z$ is an oriented
local coordinate there. These are all the conjugate pairs of $F$.
Theorem~\ref{th:germs} gives the advertised upper inclusion even for
competitors of higher dimension. Finally the origin is the sole
positive-mass node, of index $\sum_j\epsilon_jw_j$. Its local degree
attains the required Hall integer.
\end{proof}

For weights $2,5$ the four possibilities are $-7,-3,3,7$; parity alone
would not exclude $1$ and $5$. A single weight $m$ forces $|C|=m$.
There is no uniform hopping-range bound as the weights grow. Another
useful quantifier is universal indistinguishability: for any two integers
of the same parity, \emph{some} common finite-range data realize both.
Indeed with $w_*=\sin x+\ii\sin y$ and the same $M$, use
$w_*^b\bar w_*^{n-b}$ for $b=0,\dots,n$ and $n$ of the appropriate
parity large enough. The only positive-mass node has index $2b-n$.
This does not say that only parity is detectable at a \emph{given} target.

Even the precise dark set is weaker than the intensity germ. With
$g=(1+\cos x)(1+\cos y)$, use $w=g w_*$ or $w=g$ with the mass $M$.
Both second-orbital weights vanish on the two circles $x=\pi$ or $y=\pi$
and nowhere else (the extra zero of $w_*$ at the origin has positive
mass). Along those circles the mass is at most $-1$. The first Hamiltonian
has one positive-mass node of index one. The second has a sphere map in
a meridian, hence degree zero.

\section{Finite range without energy data}\label{sec:finite}

With two orbitals it is enough to know the second-orbital population
$p=(1+s)/2$, $s=m/R$. The gap and finite range make both functions
real analytic. A scalar trace shift of $H$ does not affect either.
For a regular value $t\in(-1,1)$ form $D_t=\{s>t\}$ with the ambient
orientation. If $f$ is nonzero on $\partial D_t$, put
\[
 W(f)=\frac1{2\pi}\int_{\partial D_t}\dd\arg f .
\]
This is the \emph{total oriented} winding over all boundary components.
In particular a function nonzero throughout $\overline{D_t}$ contributes
zero even when individual boundary integrals do not vanish.

\begin{lemma}\label{lem:wind}
For the gapped symbol \eqref{eq:ham}, $C=W(w)$.
\end{lemma}
\begin{proof}
Replacing the mass by $m-\lambda tR$ for $0\le\lambda\le1$ keeps
the vector nonzero: at a zero of $w$, $s=\pm1$. The final sphere map
takes $\partial D_t$ to the equator, with upper and lower regions
mapping into the corresponding hemispheres. Its degree is the degree
on the common equator, with boundary oriented as the boundary of the
upper region. To verify the sign, take a primitive of the normalized spherical area form
on each hemisphere. In polar coordinates these primitives can be taken
as $(1-\cos\theta)\dd\phi/(4\pi)$ and
$-(1+\cos\theta)\dd\phi/(4\pi)$, respectively. Their equatorial
difference is $\dd\phi/(2\pi)$, so Stokes' theorem gives the stated
integral with $\exp(\ii\phi)=w/|w|$.
\end{proof}

Write $\mathcal L=\CC[Z^{\pm1},Y^{\pm1}]$ with $Z=e^{\ii x},Y=e^{\ii y}$,
and $f^\#(Z,Y)=\overline{f(1/\bar Z,1/\bar Y)}$. Finite range means
$m=m^\#,w\in\mathcal L$. Suppose the weight is realizable in this class.
A constant $s$ gives zero degree by containment in a latitude or pole.
Otherwise the measured function determines the field element
\begin{equation}\label{eq:Q}
 Q=\frac{1-s^2}{s^2}=\frac{A}{m^2},
 \qquad A=ww^\#,\qquad Q\in\operatorname{Frac}(\mathcal L).
\end{equation}
Indeed agreement on a nonempty real open patch forces equality of
rational representatives, by clearing denominators and uniqueness of
finite Fourier coefficients of a real-analytic function.

\begin{theorem}[Energy-free Laurent rule]\label{th:finite}
Assume $s$ is nonconstant and that $p$ has a gapped two-orbital
finite-range realization. Factor the reduced numerator of $Q$ up to
Laurent units. For each
nonself prime pair $\{f_j,f_j^\#\}$ take one representative and let
$n_j$ be its multiplicity there. For any regular $t\in(-1,1)$ the exact
finite-range Hall set for $p$ is
\begin{equation}\label{eq:finite}
 \left\{\sum_j(2b_j-n_j)W(f_j):\quad
       b_j\in\{0,\ldots,n_j\}\right\}.
\end{equation}
For constant $s$ the answer is $\{0\}$ without forming $Q$.
Supplying exact band energies compatible with $p$ in this class does not reduce its set. A
specified symmetric rectangular hopping box does not reduce it either,
provided the data with any imposed energies have at least one realization
in that box.
\end{theorem}
\begin{proof}
First fix a realization, including its two energies. In the factorial
ring $\mathcal L$, a prime $f$ not associated to its reversal has the
same multiplicity $n$ as $f^\#$ in $ww^\#$. Then $w$ uses $b$ copies
of $f$ and $n-b$ of $f^\#$ up to units. Every $b$ can be obtained
by replacing individual factors by their exact reversals. This preserves
the modulus on the real torus and hence preserves $m,R,p$ and both
energies, with the trace shift unchanged. A Laurent unit
$cZ^rY^\ell$ has zero total winding by Stokes' theorem. Because
$W(f^\#)=-W(f)$, self-associated factors contribute zero and the
contribution of a nonself pair is $(2b-n)W(f)$. All these windings
exist for factors of $A$, whose real zeros are at $|s|=1$.

Now consider a prime of $A$ having any real zero. It cannot divide $m$,
as that would close the gap there. Thus its full multiplicity survives
in the reduced numerator of $A/m^2$. Any canceled prime of $A$ is
nowhere zero on the real torus, so has zero total winding. Conversely
all reduced numerator factors come from $A$ and any positive valuation
changed by cancellation can only have zero winding. Applying this
argument to every realization of $p$ proves the upper bound from $Q$
alone. Applying independent flips in one prescribed realization attains
all values, because omitting, inserting or changing the multiplicity
of a zero-weight pair has no effect on the set.

For the box assertion the width of the support of a Laurent product in
each coordinate is the sum of factor widths: the highest and lowest
powers have nonzero products of coefficients in the Laurent domain in
the other coordinate. Reversal preserves both widths. Multiplication
by a single monomial translates the new support in both coordinates to
match its old minima. This preserves modulus and total winding and
fits the original bounding rectangle of $w$. Its reflected matrix
entry also fits the symmetric box. This is not a claim for a prescribed
sparse list of bonds.
\end{proof}

\begin{corollary}[Exact sampling with a range cap]\label{cor:grid}
For hopping in $[-L,L]^2$, a uniform tensor grid of $(8L+1)^2$ exact
probability samples suffices to determine \eqref{eq:finite}. With the
energies, $(4L+1)^2$ samples suffice.
\end{corollary}
\begin{proof}
Write $s^2=B/E$ where $B=m^2$, $E=m^2+A>0$, of Laurent degrees at
most $2L$ in either direction. For two realizations, $B_1E_2-B_2E_1$
has degrees at most $4L$ in each coordinate; values on $8L+1$ nodes
per axis determine it by discrete Fourier interpolation. Thus equal
grid weights give equal $s^2$ everywhere. On a connected analytic
torus $(s_1-s_2)(s_1+s_2)=0$ forces a single global sign. Any nonzero
sample fixes it; vanishing at all nodes implies $m\equiv0$ by its
degree bound. For rational reconstruction, solve the homogeneous linear
sample equations for numerator and denominator of Laurent degrees at
most $2L$. A nonzero solution has nonidentically zero denominator since
a zero denominator forces the numerator to vanish on the grid.
Cross multiplication with the true pair gives the same field element,
even if numerator and denominator both vanish at some grid sites.
The signed function $s$ itself is fixed by the preceding global-sign argument,
so the domain $D_t$ in the winding rule is determined, not merely $Q$.
If both energies are measured with $p$ on a common $(4L+1)^2$ grid,
then $R=(E_+-E_-)/2$ gives the samples of $m=Rs$ and $A=R^2-m^2$.
Their Laurent degrees in each coordinate are at most $L$ and $2L$,
respectively, so this smaller grid determines both by interpolation.
These are sufficiency counts for exact samples, not conditioning bounds.
\end{proof}

\subsection{One data set in three model classes}\label{sec:three}
Let $d\ge1$, $w=\sin(dx)+\ii\sin y$, $m=-1+\cos(dx)+\cos y$.
The half-gap satisfies
$R^2=1+2(1-\cos(dx))(1-\cos y)\ge1$. The $d$ positive-mass zeros are
simple with index $+1$. The $3d$ negative-mass zeros are simple as well.
For the second-orbital weight $p$ the answers are
\begin{equation}\label{eq:threesets}
\begin{aligned}
 \text{finite range, two orbitals:}\ &\{-d,d\},\\
 \text{analytic, two orbitals:}\ &\{-d,-d+2,\ldots,d\},\\
 \text{analytic, at least three orbitals:}\ &\{-3d,-3d+2,\ldots,3d\}.
\end{aligned}
\end{equation}
Indeed $2Yw=Y^2-\ii(Z^d-Z^{-d})Y-1$. Its discriminant has numerator
$-Z^{4d}+6Z^{2d}-1$ over $Z^{2d}$ with only simple nonzero roots.
It is not a square in $\CC(Z)$. Gauss' lemma and the nonzero constant
term give irreducibility after Laurent localization. Its reversal
is nonassociated, since the finite support cannot equal a nontrivial
translate of itself and the two sine coefficients forbid a constant
multiple. Thus $w$ is the single contributing pair representative,
of winding $d$. At negative-mass zeros,
$p=|w|^2/[2R(R-m)]$, and at positive-mass zeros
$1-p=|w|^2/[2R(R+m)]$. Each has one conjugate pair of absolute weight
one. Theorems~\ref{th:germs} and~\ref{th:orb} now give both analytic rows.
The third row imposes only $p$, not a two-band spectral multiplicity.

For explicit middle-row witnesses put $a=\arsh(\sin y)/d$. With
$Z=e^{\ii x}$ the roots of $Z^{2d}-2\sin y\,Z^d-1$ give the identity
\begin{equation}\label{eq:sheets}
 w=\frac1{2\ii Z^d}\prod_{j=0}^{d-1}(Z-e^ae^{2\pi\ii j/d})
                     \prod_{j=0}^{d-1}(Z-e^{-a}e^{(2j+1)\pi\ii/d}).
\end{equation}
Each first-product factor vanishes at exactly one positive-mass
node and one negative-mass node. At those nodes all other factors are
nonzero. Conjugating $k$ such factors on the real torus reverses exactly
$k$ positive indices. It preserves $|w|$ and gives $C=d-2k$ at fixed
energies. Interior integers are excluded at \emph{every} finite range
for the exact target, not just the original range.

The reflected factors in \eqref{eq:sheets} remain finite Fourier sums
in $x$, holomorphic in $y$ on $|\Im y|<\arsh 1$ after reflection.
Indeed $|\Im\sin y|\le\sinh|\Im y|<1$, so the principal inverse
hyperbolic sine is holomorphic. The functions are bounded on every
smaller closed strip by periodicity. A contour shift gives a bound
$K_\beta e^{-\beta |h|}$ for each $y$-Fourier coefficient, for any
$0<\beta<\arsh 1$. Truncation at $|h|\le L$ thus incurs uniform
error $O_\beta(e^{-\beta L})$ for fixed $d,k$. For large $L$ the
straight-line interpolation remains gapped by comparison with the unit
half-gap. The finite-range truncations therefore keep the chosen
integer and approximate the \emph{fixed} $(p,R)$ to this same order.
Already $d=2$ allows trivial finite-range approximants of data whose
exact finite-range solutions have $|C|=2$.

\section{A specified domain of analytic continuation}\label{sec:strip}

We now prescribe \emph{both} diagonal spectral measures, a stronger
observation than the single weight by itself. For two bands this means
specifying the splitting and the calibrated population, together with
any scalar trace shift: the other population is the complement. For
\eqref{eq:ham} the diagonal measures are
equivalently the two diagonal resolvents
\begin{equation}\label{eq:green}
 G_{11}(\zeta)=\frac{\zeta+m}{\zeta^2-m^2-|w|^2},\qquad
 G_{22}(\zeta)=\frac{\zeta-m}{\zeta^2-m^2-|w|^2}.
\end{equation}
Indeed the first moments fix both diagonal entries and the second
moments minus their respective first moments squared determine $|w|^2$.
A scalar trace can be retained separately. Fix a reference $f$ for the
off-diagonal symbol, so the problem is to find all $g$ with $|g|^2=|f|^2$
on the real torus and specified locality. In the rest of this section
the mass is fixed, real on $\T^2$ and analytic in the required domain.

For $u,v>0$ let $\Omega_{u,v}$ be the product of the open strips
$|\Im x|<u$, $|\Im y|<v$, modulo the real periods $2\pi$.
Periodic holomorphy there is equivalent to finite weighted Fourier sums
$\sum_{r,s}|\widehat g_{rs}|e^{u'|r|+v'|s|}<\infty$ for all
$u'<u$, $v'<v$ positive. One direction follows by contour shifts on
slightly larger closed substrips, the other by locally uniform convergence.
A bound at the open domain's edge is not part of this condition.
Use $g^\star(x,y)=\overline{g(\bar x,\bar y)}$ and reflection of divisors
by $\tau(x,y)=(\bar x,\bar y)$.

\begin{theorem}[Neutral component assignments]\label{th:strip}
Let $f$ be holomorphic and periodic on $\Omega=\Omega_{u,v}$, its real
zeros transverse, and assume that $m$ is nonzero at each such zero. For each such zero $p$ let
$s_p=\operatorname{sgn}\det d(\Re f,\Im f)_p$ and let $A(p)$ be
the unique global irreducible component of $\divi f$ passing through
it. Among all periodic two-orbital competitors $H(m,g)$ with $g$ holomorphic
on this same $\Omega$ and the same diagonal spectra on $\T^2$, the complete
set of lower-band Hall integers is
\begin{equation}\label{eq:strip}
 \left\{\sum_{m(p)>0}\epsilon_{A(p)}s_p:\
 \epsilon_A\in\{-1,1\},\quad\sum_p\epsilon_{A(p)}s_p=0\right\}.
\end{equation}
Components not meeting real nodes need no signs in this formula.
\end{theorem}
\begin{proof}
Equality on the real torus extends to $gg^\star=ff^\star$ on $\Omega$
by holomorphic uniqueness on a totally real open patch. At a transverse
zero the holomorphic differentials of $f,f^\star$ are independent,
so the germ on the right has two distinct smooth transverse factors
of multiplicity one. Exactly one belongs to $g$, the other to $g^\star$.
Thus $g$ is locally a unit times $f$ or $f^\star$ and its real index
is $s_p$ or $-s_p$. The multiplicity of $\divi g$ on a global irreducible
component is constant in the divisor identity. A through-node component
of $\divi f$ cannot also be one of $\divi f^\star$, because the latter
has a different local germ there. Hence the signs must be constant on
each $A$. Merely intersecting other irreducible components elsewhere
does not merge them. Finally the indices of a global complex scalar
on the closed torus sum to zero, by Stokes' theorem applied to $\dd\arg g$
off small disks. The north-pole rule gives necessity.

For sufficiency start with the effective divisor $\divi f$ and replace
each through-node component assigned a minus sign by its reflection.
The resulting effective divisor $B$ satisfies
$B+\tau B=\divi(ff^\star)$. On the smooth complex surface $\Omega$
this divisor is Cartier. The canonical section of $\oo(B)$ has no other real zeros and has in
local frames at the torus nodes just the selected defining germs times
units. Consequently the degree of its restriction to $\T^2$ is the sum
of the selected real indices. Neutrality makes this zero. The domain
is a product of annuli, retracts onto the real torus, and is Stein.
Thus $\oo(B)$ is topologically trivial on $\Omega$ and, by the
holomorphic line-bundle Oka principle \cite{oka}, holomorphically trivial
as well. A holomorphic function $h$ has precisely divisor $B$.
The quotient $U=ff^\star/(hh^\star)$ is now everywhere holomorphic
and nowhere zero. At a real node divisors cancel locally, and its
limiting real value is positive since locally $h$ equals a nonzero
unit times $f$ or $f^\star$. The real restriction of $U$ is positive
everywhere. Its periods of $\dd U/U$ vanish since $\Omega$ retracts
to $\T^2$, where the real logarithm exists. Integrating this differential
gives a holomorphic logarithm $a$ chosen real at one point, hence on
the real torus. Then $a^\star=a$ throughout the connected domain
and $g=h e^{a/2}$ has $gg^\star=ff^\star$. This realizes the prescribed
signs without assuming the analytic divisor factors of $f$ are all
principal separately.
\end{proof}

For sufficiently thin strips only individual nodes need be chosen.
Indeed take disjoint small real-coordinate neighborhoods of the nodes.
On the compact complement of smaller neighborhoods $|f|$ has positive
minimum, so sufficiently thin complex thickenings there contain no
zeros. Each through-node component is confined to its own neighborhood.
If $n_+,n_-$ are the numbers of positive- and negative-mass nodes,
their parities agree because the total index of $f$ is zero. The
neutral sums range from $-\min(n_+,n_-)$ to $\min(n_+,n_-)$ in
steps of two. Widening either strip can tie those signs together.

\subsection{Four width regimes on a fixed torus}\label{sec:four}
For $a,b>0$ and positive integers $p,q$ consider
\begin{equation}\label{eq:covered}
\begin{aligned}
 f &= a\sin(px)+\ii b\sin(qy), & m &= \cos(px)\cos(qy),\\
 U &= \frac{\arsh(b/a)}{p}, & V &= \frac{\arsh(a/b)}{q}.
\end{aligned}
\end{equation}
The competitor is only required to be $2\pi$-periodic, not to have the
shorter periods of the data. Let $L=2pq$ and
$[-L,L]_h=\{-L,-L+h,\ldots,L\}$ when $h$ divides $2L$.

\begin{theorem}[Directional spacings]\label{th:four}
The exact Hall set for \eqref{eq:covered} with prescribed widths is
as follows.
\[
\begin{array}{@{}ccll@{}}
\toprule
x\textup{-width}&y\textup{-width}&\textup{nodes on a common component}&
   \textup{Hall integers}\\
\midrule
u>U&v>V&\textup{all}&\{-L,L\}\\
u>U&v\le V&\textup{in a column}&[-L,L]_{2q}\\
u\le U&v>V&\textup{in a row}&[-L,L]_{2p}\\
u\le U&v\le V&\textup{individual nodes}&[-L,L]_2\\
\bottomrule
\end{array}
\]
\end{theorem}
\begin{proof}
Put $P=px$, $Q=qy$. Real nodes are at $(P,Q)=(i\pi,j\pi)$ with
$i\bmod 2p$, $j\bmod 2q$ and reference index and mass sign both
$(-1)^{i+j}$. The holomorphic zero curve is smooth: $\cos P=\cos Q=0$
would require two real sines equal to $\pm1$, which cannot give $f=0$.
Thus connected paths along this curve stay on one irreducible component.
For $u>U$ successive real nodes in column $i$ are joined by the arc
\[
 Q\ \text{real},\qquad
 P=i\pi-\ii(-1)^i\arsh((b/a)\sin Q).
\]
For $v>V$ those in row $j$ are joined by $P$ real and
$Q=j\pi+\ii(-1)^j\arsh((a/b)\sin P)$.

It remains to exclude paths detouring around a missing arc. On a
column wall $\Re P=(i+\frac12)\pi$ the sine $\sin P$ is real of
magnitude $\cosh(\Im P)\ge1$. On the zero curve this would require
$b|\Im\sin Q|\ge a$. For $v\le V$ one instead has
$|\Im\sin Q|\le\sinh|\Im Q|<a/b$. Thus the full periodic walls,
not only the arcs, separate columns. Interchanging axes, row walls
are absent from the zero curve when $u\le U$. These strict interior
inequalities explain the inclusion of threshold equality in the weak
regime. Together with the arcs they give precisely the groups listed.

There are $L$ nodes of each mass sign. A complete column has $q$ of
each and total index zero. Its sign can be chosen independently, with
north contribution $\pm q$. The $2p$ column choices give the second
row. Each of $2q$ complete rows likewise contributes $\pm p$. One
common sign gives just $\pm L$. With individual nodes, arbitrary signs
at the $L$ positive nodes can be compensated by an opposite total over
the $L$ negative nodes. Theorem~\ref{th:strip} now gives attainability
as well as exclusion.
\end{proof}

Figure~\ref{fig:nodes} shows how these groups differ for $(p,q)=(2,3)$.
\begin{figure}[htb]
\centering\includegraphics[width=\linewidth]{figures/width-groups.pdf}
\caption{\textbf{How directional continuation ties node choices.}
Each panel shows the same real nodes in four columns and six rows on the
torus. Filled circles have positive reference mass; open circles have negative mass. Links indicate membership in the same complex divisor
component, not paths in real momentum space. The endpoints are always
$C=\pm12$; the displayed spacing gives the entire set between them.}
\label{fig:nodes}
\end{figure}

In the column regime there are elementary witnesses, useful in
distinguishing the full problem from a covering pullback. Put
$Z=e^{\ii x}$, $\eta=\arsh((b/a)\sin(qy))$. For $v\le V$,
\[
 r_h=\exp\!\left(\frac{\ii\pi h+(-1)^h\eta}{p}\right),\qquad
 f=\frac a{2\ii}Z^{-p}\prod_{h=0}^{2p-1}(Z-r_h).
\]
They solve $Z^{2p}-2(b/a)\sin(qy)Z^p-1=0$. The argument of the
inverse hyperbolic sine has imaginary part strictly between $-1$ and
$1$, so the roots are periodic and holomorphic. A factor and its $\star$
reflection have equal modulus and opposite indices at its column.
Independent flips attain every column sum and are finite range in $x$.
Interchanging axes, with a constant phase and conjugation if necessary,
gives the row witnesses: multiplying $\bar f$ by $\ii$ interchanges
$b\sin(qy)$ and $a\sin(px)$ in the same form.
For $(p,q)=(2,3)$ the column regime gives $-12,-6,0,6,12$ whereas
the row regime gives $-12,-8,-4,0,4,8,12$. A pullback factor from
the unit-frequency model multiplies its integer by $pq=6$ and gives
only $0,\pm12$. Thus $-6$ is a genuinely non-pullback possibility.

For $p=q=1$, triviality can also be seen without any bundle
construction. The two symbols
\begin{align*}
 g_x&=a\sin x\cos y+\ii\sqrt{b^2+a^2\sin^2x}\,\sin y,\\
 g_y&=\sqrt{a^2+b^2\sin^2y}\,\sin x+\ii b\sin y\cos x
\end{align*}
both have $|g|^2=a^2\sin^2x+b^2\sin^2y$ by direct expansion.
Their indices at the two positive-mass nodes are opposite, so both
give zero. The positive square root in $g_x$ extends to the open
strip of width $\arsh(b/a)$ in $x$ (no zero of its radicand there);
on the unwrapped strip the branch positive on the real axis is periodic
by uniqueness. The $y$ dependence has only first harmonics.
The roles reverse for $g_y$. At $a=b=1$ the common squared dispersion
is $1+\sin^2x\sin^2y$, and the common gap is exactly two. In this
unit-frequency case the threshold in each direction is
$\log(1+\sqrt2)$. If \emph{both} widths exceed it, only $-2,2$ remain.
If either does not, $0$ also occurs. Thus exact finite range along one
axis alone does not exclude the trivial band.

\section{Several independently placed width thresholds}\label{sec:multi}

The thresholds above are thresholds on inference, not transitions
of a physical Hamiltonian as a coupling changes. Covering maps can
engineer jumps of Chern class in parameterized Hamiltonians
\cite{kaufmann}. Here one \emph{keeps the spectral data fixed} while
successively excluding possible completions.

Take positive integers $\ell_j$, positive $a_j,b_j$, and real
$\alpha_j$ distinct modulo $\pi$, $1\le j\le J$. Set
\begin{align}
 f_j&=a_j\sin(x-\alpha_j)+\ii b_j\sin(\ell_j y),
      & f&=\prod_{j=1}^J f_j,\nonumber\\
 B_j(x)&=\prod_{h\ne j}\frac{\sin^2(x-\alpha_h)}
                            {\sin^2(\alpha_j-\alpha_h)},
      & M&=\sum_j B_j(x)\cos(x-\alpha_j)\cos(\ell_j y).
 \label{eq:multi}
\end{align}
This is one two-orbital system $H(M,f)$, not a product of Hilbert
spaces. The real nodes belonging to distinct $f_j$ are disjoint by the
offsets. On each column of $f_j$, $B_h=\delta_{hj}$. At its nodes
$M=\pm1$ agrees in sign with the winding of $f_j$, hence with that of
$f$ (the other factors are nonzero). Thus the half-gap has positive
minimum. The reference symbol and the mass have finite range.

\begin{theorem}[Independent width thresholds]\label{th:many}
Fix $u>\max_j\arsh(b_j/a_j)$ and set $V_j=\arsh(a_j/b_j)/\ell_j$.
At width $v$ the exact Hall set for \eqref{eq:multi} is
\begin{equation}\label{eq:many}
 \left\{2\sum_j \ell_j d_j:\
 \begin{aligned}
  &d_j\in\{-1,1\} &&\text{if } v>V_j,\\
  &d_j\in\{-1,0,1\}&&\text{if } v\le V_j
 \end{aligned}\right\}.
\end{equation}
For any fixed $\ell_j$ the digit restrictions switch at any prescribed
positive $V_j$ by taking $a_j/b_j=\sinh(\ell_jV_j)$ and then choosing $u$.
To make each distinct prescribed width a strict change of the \emph{observable
Hall set}, take $\ell_j=3^{j-1}$. Exceeding $r$ of the $J$ distinct
thresholds then leaves exactly $2^r3^{J-r}$ possibilities.
\end{theorem}
\begin{proof}
The vertical arcs of Theorem~\ref{th:four} join all nodes of each
column of $f_j$ on $\Omega_{u,v}$; the horizontal arcs join both
columns when $v>V_j$. A through-node component of $\divi f_j$
cannot coincide with any component of $\divi f_h$ or its reflection
for $h\ne j$, or that other factor would also vanish at its real node.
Crossings off the real torus do not mix multiplicity assignments.
Hence the divisor necessity of Theorem~\ref{th:strip} applies to
\emph{all} competitors even without a factorization of the competitor
into these $J$ functions. Each of two columns contributes $\pm\ell_j$;
when they are tied the two signs agree. This gives the upper inclusion.

For the choices $d_j=\pm1$ take $f_j$ or $f_j^\star$. For zero, allowed
when $v\le V_j$, take
\[
 h_j=\sqrt{a_j^2+b_j^2\sin^2(\ell_j y)}\,\sin(x-\alpha_j)
       +\ii b_j\sin(\ell_j y)\cos(x-\alpha_j).
\]
Its radicand has no zeros in the open strip, so positivity on the real
axis selects a periodic holomorphic square root. On the real torus
the two squared terms give exactly $|f_j|^2$. At a node set
$A=\cos(x-\alpha_j)$ and $B=\cos(\ell_j y)$, both signs.
The Jacobian of $f_j$ has sign $AB$, that of $h_j$ has sign $B$
since the two derivative factors both carry $A$. Thus it reverses
the column $A=-1$ and preserves the other. Products of the independent
choices attain \eqref{eq:many} while preserving the gap and spectra.
Finally balanced ternary digits in $\{-1,0,1\}$ are unique: the
largest differing digit of place $3^k$ dominates all smaller digit
differences, whose sum in absolute value is at most $3^k-1$. This
proves the cardinality claim.
\end{proof}

Digit restrictions need not all be visible for arbitrary weights. For
$\ell_1=\ell_2=1$, locking just the first digit leaves
$d_1+d_2\in\{-2,-1,0,1,2\}$ unchanged. Distinct representations are
the reason to specify the weights as well as the widths.

For $(\ell_1,\ell_2)=(1,3)$, $(\alpha_1,\alpha_2)=(0,\pi/2)$ and
$a_j=b_j=1$, the mass is $\cos^3x\cos y+\sin^3x\cos(3y)$.
Assuming $u>\arsh1$, the thresholds in $v$ are $V_2=\arsh(1)/3$
and $V_1=\arsh(1)$. One can read the integer half-values as
$d_1+3d_2$. For $v\le V_2$ all even integers from $-8$ to $8$
occur; for $V_2<v\le V_1$ only $\pm4,\pm6,\pm8$ occur; for $v>V_1$
only $\pm4,\pm8$ remain. Even in the last regime the magnitude is
not unique, and all four solutions have finite-range witnesses.
Figure~\ref{fig:digits} displays the surviving integers.
No universal norm or range cap is asserted as $J$ grows.

\begin{figure}[htb]
\centering\includegraphics[width=\linewidth]{figures/fixed-spectra.pdf}
\caption{\textbf{Three width regimes for one fixed spectrum.}
In the $(\ell_1,\ell_2)=(1,3)$ example, dots are the exact attainable
values $C=2(d_1+3d_2)$; dashes are exclusions. Crossing $V_j$ strictly
above threshold forbids $d_j=0$ but not $d_j=\pm1$. Threshold equality
belongs to the less restrictive regime.}
\label{fig:digits}
\end{figure}

\section{Exact data and the cost of finite precision}\label{sec:noise}

The preceding spectral sets need not describe a stable inference
from finite-precision data. We separate three senses of approximation.

\begin{theorem}[Finite interpolation without a range cap]\label{th:interp}
For any continuous $F:\T^2\to[0,1]$ with $F(k_*)=1$, any finite
sample set $S$, and any $\delta>0$, a gapped real-symmetric finite-range
two-orbital Hamiltonian of Hall integer zero has a registered reference
intensity equal to $F$ on $S\cup\{k_*\}$ and within $\delta$ of $F$
uniformly.
\end{theorem}
\begin{proof}
Put $v=(\sqrt F,\sqrt{1-F})^T$. Approximate its components uniformly
by a real trigonometric polynomial vector $b$. Include $k_*$ in $S$,
removing duplicates. For $s\in S$ put
\[
 D(k,t)=2-\cos(k_x-t_x)-\cos(k_y-t_y),\qquad
 \lambda_s(k)=\prod_{\substack{t\in S\\t\ne s}}\frac{D(k,t)}{D(s,t)} .
\]
The denominators are nonzero and $\lambda_s(t)=\delta_{st}$ on $S$.
Set $b'=b+\sum_s(v(s)-b(s))\lambda_s$. Its uniform error is bounded
by $(1+\sum_s\|\lambda_s\|_\infty)\|b-v\|_\infty$, arbitrarily
small for this fixed set. It never vanishes if this error is less than
one, and $b'(k_*)=(1,0)^T$. The finite-range Hamiltonian
$\|b'\|^2 I-2b'b'^T$ has energies $\pm\|b'\|^2$ and a global real
occupied eigenvector. Its reference weight is $(b'_1)^2/\|b'\|^2$.
Uniform continuity of normalization near the unit sphere gives the
desired estimate and equality at the specified sites. The construction
does not keep prescribed energies or a fixed support box.
\end{proof}

The fixed-target approximation after \eqref{eq:sheets} kept approximate
energies but changed the integer by an even amount. There is a separate,
worst-case obstruction for opposite parities in which \emph{both}
targets may move with the range.

\begin{theorem}[Exponential approach of opposite parities]\label{th:precision}
For every multiple of four $n\ge24$, two finite-range two-orbital
Hamiltonians with the same mass and box radius at most $4n$ have
integers $1$ and $0$, operator norm at most $\sqrt{11}$ and half-gap
at least $\sqrt3/4$. Their second-orbital weights and energy
half-splittings differ in sup norm by $O(e^{-n/32})$ with an absolute
constant.
\end{theorem}
\begin{proof}
Use $w_*=\sin x+\ii\sin y$, $M=-1+\cos x+\cos y$, and
$t=|w_*|^2\in[0,2]$. Define
\begin{align*}
 G_n(t)&=\Pr\{\mathrm{Bin}(n,t/2)\ge n/4\},\\
 S_n(v)&=1-\sum_{j=1}^n a_j v^j,\qquad
       \sqrt{1-v}=1-\sum_{j\ge1}a_j v^j,\\
 w_o&=G_n(t)w_*,\qquad
 w_e=G_n(t)\sqrt2\,S_n(1-t/2).
\end{align*}
The binomial polynomial is positive for $t>0$, and the coefficients
$a_j$ are positive and sum to one by continuity at $v=1$. Thus
$\sqrt{1-v}\le S_n(v)\le1$ on $[0,1]$. The field $w_o$ retains
the north index one of $w_*$ (a positive factor does not change the
phase on a punctured circle). The field $w_e$ is real and therefore
has degree zero. The polynomial degrees and the second harmonics of
$t$ give box radius $\max(2n+1,4n)=4n$. Both magnitudes are bounded
by $\sqrt2$ and $|M|\le3$.

To check the gap, $M^2+t=1+2(1-\cos x)(1-\cos y)\ge1$. Where
$|M|<1/2$ one has $t\ge3/4$. The binomial lower-tail bound
$\Pr\{X/n-p\le-h\}\le e^{-2nh^2}$ \cite{hoeffding}, with
$p=t/2\ge3/8$ and $h=1/8$, gives $G_n\ge1-e^{-n/32}\ge1/2$.
Since $\sqrt2 S_n(1-t/2)\ge\sqrt t$, each off-diagonal magnitude
there is at least $\sqrt3/4$. Outside this region the mass itself
suffices. This establishes the uniform norm and gap assertions.

For $t\le1/4$ the upper-tail inequality likewise gives $G_n\le
e^{-n/32}$. For $t\ge1/4$, $1-t/2\le7/8$ and the omitted square-root
tail has magnitude at most $(7/8)^{n+1}$ using $\sum a_j=1$.
Consequently the absolute difference of magnitudes is uniformly
$O(e^{-n/32})$. The Euclidean norm $(M^2+|w|^2)^{1/2}$ is
1-Lipschitz in the magnitude; the lower gap bound and bounded mass
make $(1+M/R)/2$ Lipschitz in $R$ on this range. Both weights are
one at the origin, so it can serve as their common reference.
\end{proof}

\paragraph{When a positive tolerance exists.}
At a fixed box radius, norm bound and positive half-gap bound, the space
of two-orbital coefficients is compact: its Fourier coefficients are
bounded by the sup norm of the symbol and the constraints are closed
in a finite-dimensional space. Uniformly close gapped Hamiltonians
have the same integer by straight-line interpolation, so each parity
class is closed there. Its image in the continuous $(p,R)$ data is
compact and the two parity images are disjoint by Theorem~\ref{th:germs}
(a completely dark two-orbital band has degree zero). If both are
nonempty their minimum distance is positive. This argument does not
supply a quantitative lower bound as range grows.

Prescribing a wider strip without bounding the symbol there does not
separate all the integers excluded on that strip from approximate real data.
For example, take $p=q=a=b=1$ in \eqref{eq:covered} and widths
$u,v>\log(1+\sqrt2)$. The factor $g_x$ above has degree zero for the
fixed mass, and trigonometric polynomials approximate it uniformly on
the real torus. These polynomials extend to every strip and their
integers remain zero once the real error is small enough to preserve
the gap. Their squared moduli approach the specified spectrum although
degree zero is impossible for an exact factor on the wider strip. In contrast fix $m$, a domain $\Omega$, a
target $|f|^2$, and $\sup_\Omega|g|\le B$. If a sequence of such $g$
had squared moduli converging uniformly on $\T^2$ to $|f|^2$, Montel
compactness gives a subsequence locally uniformly convergent on
$\Omega$. Its limit is an exact factor and is uniformly approximated
on the real torus. Since the target gap is positive, the late
Hamiltonians are homotopic to the limit through gapped Hamiltonians.
This rules out integers outside the exact set for all sufficiently
small uniform errors in the squared modulus. The resulting tolerance
depends on the target, domain and bound, and is not a rate of recovery.

\section{Numerical controls and limits}

Finite computations test the constructions, not the upper inclusions.
For \eqref{eq:sheets}, oriented spherical areas of the two triangles
in each plaquette of shifted $51^2$ grids reproduced $d-2k$ for every
$k=0,\dots,d$ at $d=1,2,3,5$. The maximum sampled weight error was
below $7\cdot10^{-16}$ and the half-splitting error below
$3\cdot10^{-15}$. For Theorem~\ref{th:precision}, $n=32$ on an
$81^2$ grid gave maximum differences $2.7495\cdot10^{-7}$ in weight
and $4.5069\cdot10^{-7}$ in half-splitting, with sampled minimum
half-gap $0.79587$. These grid values are not uniform estimates.

Direct Hermitian eigensolvers and oriented plaquette phases
\cite{fhs} on $64^2$ and $128^2$ grids gave the signed-sum sets for
weights $(3)$, $(2,5)$ and $(1,1,3)$. Across those runs all registered
weight differences were below $2\cdot10^{-15}$. For $(2,5)$ the
off-reference overlap with another fixed momentum changed by more
than $0.97$. In the interpolation construction, cutoffs $4,10,20$
gave grid sup errors $0.1514,0.01143,0.0006845$ on $128^2$ while
matching the three constrained grid sites to rounding accuracy.
For the directional model a graph enumeration of neutral assignments
for $1\le p,q\le4$ in the four regimes gave the predicted sets in all
64 cases. The 16 column choices for $(2,3)$ gave all five column
integers on $37^2$ and $73^2$ meshes. All nine product choices for
the two-threshold example reproduced the three nested sets on the
same meshes. The largest squared-modulus discrepancy in these
directional checks was below $3\cdot10^{-15}$. Link phases may use
the opposite overall integer sign from our convention; all compared
sets are symmetric, and signs for individual witnesses must be
converted together with the chosen projector. In particular the signed-sum
eigensolver uses $-H$ and the complementary reference orbital. This leaves
the reported scalar slice unchanged: in two dimensions
$\tr[(I-P)(I-P_*)]=\tr(PP_*)$ for rank-one $P,P_*$.

The inverse statements require resolved, calibrated probabilities
in a common periodic basis. Uncalibrated matrix elements, unresolved
bands, interacting response functions, arbitrary pair intensities and
prescribed sparse hopping graphs are different observations or model
classes. The exact sampling bounds are not estimators for noisy data.
Neither a matching lower bound for the opposite-parity construction
nor an optimal finite-range approximation exponent is established here.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text.
Mark Gladden directed the research at EQP.ai, selected the problems,
developed research and validation methods, and oversaw the work.
Astra 6.2 assisted with mathematical derivations, literature analysis,
computational checks, and manuscript preparation. The results are
presented with written proofs. No human proof verification or
formalization is claimed.

\end{document}